\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,geometry,fancyhdr,microtype}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{RGB}{22,51,74}
\definecolor{teal}{RGB}{0,101,102}
\allowdisplaybreaks
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}

\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Ozaki's Realization Problem at Two:\\[3pt] Unramified Iwasawa Modules Annihilated by Two\par}
\smallskip\par Requirebuzz
\end{center}

\noindent\textbf{Abstract.} Every finitely generated $\mathbf F_2[[T]]$-module occurs as the unramified Iwasawa module of a noncyclotomic $\mathbf Z_2$-extension. We realize the ordinary class groups at all finite layers with their full action, norm maps and ideal-extension maps. The construction combines an anticyclotomic tower over $\mathbf Q(i)$ with prescribed tame residue characters and removes the horizontal coinvariants by choosing suitable ramified prime classes. The result concerns modules annihilated by $2$, not arbitrary dyadic modules of $\lambda=0$.\par
\section{Statement}\label{statement}

Put \(\Omega=\mathbf F_2[[T]]\). For a number field \(B\) put \(A(B)=\mathrm{Cl}(B)[2^\infty]\), using the ordinary ideal class group.

\textbf{Theorem.} Given any finitely generated \(\Omega\)-module \(M\), there are a number field \(K\) and a noncyclotomic \(\mathbf Z_2\)-extension \(K_\infty/K\), with generator \(\gamma\) corresponding to \(1+T\), such that the degree-\(2^n\) layers satisfy \[
 A(K_n)\simeq M/T^{2^n}M\qquad(n\geq 0).
\] These are equivariant isomorphisms with norms given by quotient maps. In particular the unramified Iwasawa module is isomorphic to \(M\). Ideal extension from \(n\) to \(m\ge n\) is induced by multiplication by \(T^{2^m-2^n}\). There is a unique prime above 2, totally ramified vertically. We can take \(K\) quadratic over a finite layer of the anticyclotomic \(\mathbf Z_2\)-extension of \(\mathbf Q(i)\), with trivial horizontal action on all the groups. There are infinitely many choices, even with disjoint sets of odd ramified rational primes for successive quadratic extensions.

Write \[
 M=\Omega^r\oplus\bigoplus_{b=1}^t\Omega/(T^{a_b}),\qquad a_b\ge1.
\] The base layer over which the quadratic extension is made can be chosen using only \(r,t\). In particular one may take the smallest power of two \(d\ge\max(4,r+4t+2)\) for its degree over \(\mathbf Q(i)\). Then \([K:\mathbf Q]=4d\). In particular the result prescribes all finite elementary divisors together with arbitrary \(\mu=r\) when the whole module is killed by 2.

\section{The vertical units}\label{the-vertical-units}

Let \(k=\mathbf Q(i)\), \(k_\infty/k\) its anticyclotomic \(\mathbf Z_2\)-extension, \(x\) a topological generator, \(k_m\) its degree-\(2^m\) layer and \(c\) complex conjugation. For existence, the maximal abelian pro-2 extension unramified away from 2 has Galois group given by the pro-2 local units modulo global units, by class field theory and class number one. After tensoring with \(\mathbf Q_2\) the local logarithm gives \(\mathbf Q_2(i)\). Project to the negative eigenspace of \(c\) and take the image lattice. Hence \(cxc=x^{-1}\), and the unique dyadic prime is totally ramified. Every odd rational prime inert in \(k\) splits completely over \(k\) in this tower, since all reflections square to one. The first layer is \(k(\sqrt i)=\mathbf Q(\zeta_8)\), since the square classes unramified outside 2 are generated by \(i,1-i\) and only the line of \(i\) is \(c\)-stable.

For a cyclic 2-extension \(B'/B\) of totally imaginary fields with a single ramified prime, totally ramified, norm identifies \(A(B')_{\operatorname{Gal}(B'/B)}\) with \(A(B)\). Indeed in the Galois group of the upstairs Hilbert 2-class field over \(B\), inertia maps isomorphically to the cyclic group. Its normal closure has quotient the indicated coinvariants, and this quotient corresponds precisely to the downstairs Hilbert 2-class field by unramified base change and total ramification. This also proves the asserted identification by norm. Thus \(A(k_m)=0\) by Nakayama's lemma for finite 2-groups.

Write \(P_m\) for the 2-units of \(k_m\) modulo squares, additively. There exist norm-compatible \(v_m\in P_m\) of odd dyadic valuation with \(v_1=[1-\zeta_8]\), \(v_0=[1-i]\). Indeed for any vertical interval with group \(G\), use the actual 2-units. Hilbert 90 and the divisor sequence away from 2 give vanishing of their \(H^1\): all invariant away-divisors extend and the lower class group has odd order, so the possible quotient is killed both by that odd order and by \(|G|\). The rational representation is a sum of regular characters by the 2-unit theorem, since the single dyadic place cancels the constant term and the complex places over each lower complex place form one free orbit. The cyclic Herbrand quotient is one (finite groups contribute one, and a regular lattice has trivial Tate cohomology), so norms are onto. The indicated initial elements have the required norm. Their dyadic valuations are one at the initial levels, and norms preserve this valuation.

Let \(u_m\) define \(k_{m+1}/k_m\) by a square root. It is represented by a 2-unit since its odd-prime valuations are even and the away-class group has odd order. For \(j<m\) its norm to \(k_j\) is \(u_j\) modulo squares. In fact take a square root \(w\) in \(k_{m+1}\), on which \(x^{2^m}\) acts by negation. The product of \(x^{2^j l}w\) for \(0\le l<2^{m-j}\) is negated by \(x^{2^j}\) and fixed by its square. Its square is the norm in question. As \(u_0=[i]\), each \(u_m\) has even dyadic valuation and is represented by an ordinary unit modulo squares (use odd order of the dyadic ideal class).

For \(D=2^m\) we have \[
 P_m=\mathbf F_2[\operatorname{Gal}(k_m/k)]v_m\oplus\mathbf F_2 u_m,
\] where the group ring means that of the cyclic group of order \(D\). Indeed the sum of the \(D\) translates of \(v_m\) is \([1-i]\), still nonzero since for \(m\ge1\) the only quadratic subfield over \(k\) is \(k(\sqrt i)\), and at \(m=0\) odd valuation suffices. Thus the regular summand injects, as every nonzero submodule of the cyclic regular module in characteristic two contains its invariant line. The invariant \(u_m\) is distinct from that line, since adjoining \(\sqrt{1-i}\) would give over \(k\) a compositum of a degree-\(D\) cyclic extension and a disjoint quadratic extension, noncyclic for \(m\ge1\). At \(m=0\) independence is direct. Finally \(\dim P_m=D+1\) by the 2-unit theorem including the torsion contribution.

Modulo \(u_m\), conjugation on the limit sends \(v\) to \(a v\), with \(a\overline a=1\) in \(R=\mathbf F_2[[x-1]]\), the bar denoting \(x\mapsto x^{-1}\). At level one \((1+x)v_1=[1+\sqrt2]\) and \((1+c)v_1=[\zeta_8]\) by \((1-i)/(1-\zeta_8)^2=i(1+\sqrt2)\) and direct division (here \(i\) and \(-1\) are squares). Also \(u_1=[\zeta_8(1+\sqrt2)]\). Indeed these two displayed unit classes span the two-dimensional ordinary unit space modulo squares: \([1+\sqrt 2]\) has trivial norm class and is nonzero as \((1+x)v_1\), and \([\zeta_8]\) norms to \([i]\). The norm of \(u_1\) is \([i]\) and \(u_1=[\zeta_8]\) would make \(k_2/\mathbf Q\) abelian. Hence \(a\equiv x\pmod{(x-1)^2}\). Write \(a=b/\overline b\) by Hilbert 90 in \(\mathbf F_2((x-1))\), and \(b=(x-1)^jB\) with \(B\) a unit. Then \(a=x^j B/\overline B\) and \(j\) is odd because every unit quotient is 1 modulo \((x-1)^2\). Rescaling \(v\) by the inverse of \(x^{(j-1)/2}B\) gives \[
 cv=xv\pmod{u},\qquad e=(x-1)v,\qquad ce=e\pmod{u}.
\] This preserves \(v_0\) and norm compatibility, though the new \(v_1\) need not equal the original choice. The images of the ordinary units modulo \(u_m\) are generated by \(e_j=x^je\), \(0\le j<D\), with the single relation \(\sum_j e_j=0\). This follows by taking the augmentation kernel in the regular summand. The valuation map modulo 2 does detect ordinary unit classes since the dyadic ideal has odd order.

\section{Which tame rows can be prescribed?}\label{which-tame-rows-can-be-prescribed}

Fix \(d=2^N\) sufficiently large, \(F=k_N\), \(F_n=k_{N+n}\), \(\gamma=x^d\), \(T=\gamma-1\). Choose a rational prime \(q\) inert in \(k\), and one compatible chain of primes above it. The additive square character \(\chi\) of the residue field \(\mathbf F_{q^2}\) gives a row on compatible 2-units \[
 L(z)\bmod T^{2^n}=\sum_{u=0}^{2^n-1}\chi(\gamma^{-u} z_{N+n})\gamma^u.
\] All rows kill \(u_{N+n}\) by complete splitting. The formula is compatible by the norm on split residue fibers and is \(\Omega\)-linear. A row on the ordinary units is recorded by its \(d\) entries \(L(e_j)\) for \(0\le j<d\). At any finite level these columns and their vertical translates span exactly the needed image, despite the relation among them.

Here is the finite prescription at \(F_l\), with \(l\ge1\). Write \(D=d2^l\). Take the reflection \(s=x^b c\) modulo \(x^D\). Its action on \(e_j\) is \(e_{b-j}\) with indices modulo \(D\). A row corresponds to bits \(\alpha_j=\chi(e_j)\) at this level.

\begin{itemize}
\tightlist
\item
  For even \(b\), every symmetric list \(\alpha_j=\alpha_{b-j}\) vanishing at both fixed indices is attainable.
\item
  For odd \(b\), every symmetric list with \(\sum_{j\ {\rm even}}\alpha_j=1\) is attainable.
\end{itemize}

To see this, take the finite Galois extension of \(\mathbf Q\) obtained by adjoining to \(F_l\) the square roots of its 2-units. We may also adjoin the square roots of finitely many elements and all their conjugates as described below. For rational Frobenius lifting \(s\), the residue character on the base square classes is given by the square of this lift acting on the corresponding square roots, since the residue degree in \(F_l\) is two. Changing the lift by a Kummer functional \(\phi\) changes the bits by \(\phi((1+s)e_j)\), with \(\phi\) here chosen to kill \(u_{N+l}\). Such functionals on the \(e_j\) are exactly the lists of even sum, by the single relation above, and they extend to the full Kummer space by linear algebra. Every functional is available by elementary quadratic Kummer theory. Chebotarev gives infinitely many primes and choices of a prime above each with the specified lift.

For even \(b\) the reflection is conjugate to complex conjugation, so one starts with an order-two lift. Assign one functional value per two-cycle and correct its total parity at a fixed index. For odd \(b\) there are no fixed indices. Each pair joins an even index to an odd one. Every lift has a symmetric residue row, as the Frobenius preserves the square character and \(u_{N+l}\) is killed. The sum over even indices evaluates the class \(\sum_{j\ {\rm even}}e_j=[1-i]\), by the norm of \(v\). The prime has \(q\equiv3\pmod8\), as seen by restricting \(s\) to \(k_1=\mathbf Q(\zeta_8)\), where \(x\) acts by the fifth power. Hence the class has value 1 by its norm 2 to \(\mathbf Q\) and \((2/q)=-1\). Differences between the desired and initial lists therefore have even sum on the pairs, exactly what an even-sum functional can achieve.

If \(j,k\) are distinct base indices, \(b=j+k-hd\), we can in particular prescribe just the two entries \[
 L(e_j)=f,\qquad L(e_k)=\gamma^h\overline f\pmod{T^{2^l}}.
\] For equal parities \(f\) is arbitrary, and for opposite parities \(f(0)=1\) suffices, with \(f(0)\) the augmentation in \(T\). Indeed the reflection takes \(\gamma^{-u}e_j\) to \(\gamma^{u-h}e_k\). Zero rows are available for even \(b\).

We also need independent values on elements \(\pi_w\in F\) generating odd powers of previously chosen primes \(w\) over distinct rational primes. If \(s\) moves each such \(w\) in \(F\), then \((1+s)[\pi_w]\) are independent modulo the 2-unit classes by their valuations at these primes and their moved partners. Those valuations on the selected supports remain odd at \(F_l\) because the primes split completely. Thus including these elements and their conjugates in the Kummer space permits arbitrary further bits \(\chi(\pi_w)\) independently of the unit row. This uses restriction of the Galois group of the enlarged normal extension onto \(\operatorname{Gal}(F_l/\mathbf Q)\), so no splitting of that restriction is assumed.

\section{The exact genus calculation}\label{the-exact-genus-calculation}

Each of our \(s_0\) rows is attached to a chosen prime of \(F\), all over distinct rational primes. Write \(Z=\Omega^{s_0}\), and let \(L:\Omega^d\to Z\) be their matrix on \(e_0,\ldots,e_{d-1}\). At every level the reduction of its image is the set of tame character vectors of the ordinary units.

We will use a quadratic extension \(K/F\) with precisely these odd primes ramified. Put \(K_n=KF_n\) and let \(\Delta\) be the horizontal quadratic group. The fields are disjoint over \(F\) by odd ramification. We use two possibilities for the unique dyadic prime.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the ramified case, take the square root of \(\pi_2\prod_w\pi_w\), with each factor generating an odd power of the named prime and \(\pi_2\) the dyadic factor. The unique dyadic prime is totally ramified in every \(K_n/F\). Indeed both the indicated radical and its product with the first vertical radical have odd valuation, while the first vertical field is already totally ramified. These exhaust the three quadratic subfields for \(n\ge1\), so no nontrivial unramified quotient of the abelian 2-group at this prime is possible (equivalently, the global inertia subgroup is the entire group).
\item
  In the inert case we will ensure that the sum of the chosen residue characters annihilates the ordinary units of \(F\) and takes value 1 on the odd-valuation 2-unit \(v_N\). The ray sequence and \(A(F)=0\) then give a quadratic extension unramified at the dyadic prime, ramified at all the chosen odd primes, and inert at the dyadic prime. Indeed by global reciprocity the value on \(v_N\) computes its dyadic Frobenius character. Unramified local base change leaves the vertical extension totally ramified at the one dyadic place.
\end{enumerate}

In either case \(K_\infty/K\) has only one prime above 2 and it is totally ramified. The tower is noncyclotomic, since over \(k\) the cyclotomic and anticyclotomic \(\mathbf Z_2\)-extensions have finite intersection by the two different actions of conjugation, and finite base change cannot make them commensurable.

Put \(Z_n=Z/T^{2^n}Z\), \(L_n=L\bmod T^{2^n}\) and let \(\epsilon\) sum the augmentations of all rows. Then \[
 A(K_n)_\Delta\simeq
 \begin{cases}
 Z_n/\operatorname{im}L_n & \text{in the ramified case},\\
 \ker(\epsilon:Z_n\to\mathbf F_2)/\operatorname{im}L_n
       & \text{in the inert case}.
 \end{cases} \tag{1}
\]

For clarity, let \(H_n\) be the Hilbert 2-class field of \(K_n\). The maximal subfield abelian over \(F_n\) corresponds, over \(K_n\), to the horizontal coinvariants, since a lift of the cyclic generator and the abelian kernel generate \(\operatorname{Gal}(H_n/F_n)\). This subfield is also the maximal abelian pro-2 extension of \(F_n\) containing \(K_n\) and unramified over it. At each place the allowed inertia quotient of the local units is exactly the one in \(K_n/F_n\): unramifiedness above forces injectivity on inertia, and killing those local kernels suffices. Since \(A(F_n)=0\), class field theory gives the direct sum of the local inertia groups modulo the ordinary unit relations. More explicitly, one may first use a ray modulus through which the local characters factor, take the 2-primary quotient of its ray sequence, and then impose those local kernels. Restriction to \(K_n\) sums all coordinates. In the ramified case one removes the dyadic coordinate using that sum; in the inert case only the tame coordinates occur. This proves (1). Norms in (1) are the projections, because the tame fibers split vertically and the local norm adds their bits. The abelian subfield at the lower level base-changes into its counterpart at the upper level by unramified base change, so this local norm calculation computes the actual transition on class-group coinvariants.

We record how to force the equality of the class groups with (1). At \(n=0\) take a previously selected prime \(w\), totally ramified in \(K/F\), and its unique upstairs prime \(W\). To compute its image in (1), take a local uniformizer at \(W\), norm to \(F\), raise to the odd power defining \(\pi_w\) and remove the principal idele \(\pi_w\). At each other odd designated prime the resulting coordinate is \(\chi(\pi_w)\), signs being immaterial. This computes the image of \(W\) in the elementary abelian group (1). Its own coordinate need not be known if the quotient calculation ignores that coordinate.

If classes of such \(W\) span (1) at \(n=0\), they generate \(A(K)\) by Nakayama. They split completely in the vertical tower, since the underlying odd primes do. At each higher level their lifts norm to these classes, so one-prime descent and Nakayama again give generation by those lifts. Each is fixed by the horizontal involution by total ramification. Thus all \(A(K_n)\) equal their horizontal coinvariants. Throughout, a prime class means its projection to the 2-primary part.

\section{With finite summands}\label{with-finite-summands}

Assume \(t\ge1\). Take \(d\) a power of two large enough to partition \(0,\ldots,d-1\) into \(t\) consecutive blocks of size at least three, with the first of size at least \(r+t+3\). Fix \(B=2^l>1+\max_b a_b\). The following are target rows up to \(T^B\), all achievable by Section 3.

\begin{itemize}
\tightlist
\item
  Within each block put one row for each adjacent pair, with entries \(1,1\) and all other entries zero. There are \(d-t\) such rows, called tree rows. Their reflections have odd exponent. Choose them first.
\item
  If the block starts at \(j\), put one further row on \(j,j+2\), with \(f=T^{a_b-1}\) and \(\gamma^h\overline f\) as in Section 3, choosing \(h=0\) or \(1\) of parity opposite to \(a_b-1\).
\item
  Finally choose \(r\) zero rows to the given precision, using even reflection exponents.
\end{itemize}

There are \(s_0=d+r\) rows. In each block eliminate its successive differences, leaving the constant vector as the remaining domain coordinate. The target matrix then has identity pivots from the tree rows, and the additional block pivot is \[
 T^{a_b-1}(1+\gamma^{h-(a_b-1)}).
\] It has valuation \(a_b\), since the exponent of \(\gamma\) is odd. These fixed invertible row and column operations preserve congruence modulo \(T^B\). After rescaling the target pivots to \(1\) or \(T^{a_b}\), the actual transformed matrix is the target multiplied on the left by an invertible matrix: divide the error in each column by its target pivot and use it as a correction to that column of the identity. All corrections lie in \(T\Omega\). Consequently the actual cokernel is \(M\). Formula (1) in the ramified case gives its stated quotients at every level, compatibly with norms.

At the base, eliminate each additional block row by adding the first two tree rows of its block if \(a_b=1\); if \(a_b>1\) the row is already zero. The \(r\) last rows need no elimination. Thus the quotient coordinates ignore every tree row after the first two in the first block. Use \(t+r\) of those ignored rows as the primes \(w\) of Section 4. The reflection fixing each of these primes has odd exponent modulo \(d\), whereas every additional block or last row uses an even reflection. In the Galois field \(F/\mathbf Q\) the decomposition group at a selected prime has just the identity and its specified reflection, so every such even reflection moves every selected \(w\). Prescribe the further character bits on the \(\pi_w\) in Section 3 so that the images of the \(t+r\) primes form the standard basis in the \(t+r\) quotient coordinates. This is possible because the tree contributions to these coordinates involve only already chosen primes, and never the prime's own coordinate. The choice is made while selecting the additional rows. Section 4 now proves the result in this case.

\section{The free case}\label{the-free-case}

Let \(t=0\), take \(d\ge r+2\) a power of two with \(d\ge4\), and take \(B=2^l\ge4\). Use the \(d-1\) adjacent tree rows along the entire interval, and a closing row with entries \(1,\gamma\) at \(d-1,0\) respectively, all to precision \(T^B\). All these rows use odd reflections and the closing row uses \(h=1\). Add \(r\) zero rows to that precision with even reflections.

At the base every column sums to zero, so the sum of characters kills ordinary units. Its value on \(v_N\) is 1. In fact, if \(S\) is the sum of these \(\Omega\)-valued row maps on 2-units, then \[
 T S(v)=\sum_{j=0}^{d-1} S(e_j)\equiv 1+\gamma=T\pmod{T^B}.
\] The identity uses the telescoping sum \((x^d-1)v\). Thus \(S(v)\) has augmentation one. We may use the inert construction of Section 4.

For the actual matrix, the first \(d\) rows are a square matrix with determinant of valuation one: the target determinant is \(1+\gamma=T\). Write \(H\) for this square matrix and \(J\) for the remaining rows. At each level put \(Q=2^n\). In \((\Omega/T^Q)^d\) the image of \(H\) equals the kernel of the sum of the first \(d\) augmentations. Indeed it lies there and has codimension one over \(\mathbf F_2\) by the Smith form, including when \(Q=1\). Also \(C=JH^{-1}\) is integral with entries in \(T^{B-1}\Omega\) by the adjugate formula. Subtract \(C\) times the first \(d\) rows from the last \(r\), and make the same coordinate change in the target. This preserves total augmentation, and makes the relations zero in the last \(r\) entries. In the total augmentation kernel modulo these relations, projection to the last \(r\) entries is now bijective. Injectivity follows from the description of \(\operatorname{im}H\); surjectivity follows by selecting the first coordinate to cancel the given augmentation. This argument takes the kernel \textbf{after} finite reduction and is compatible with all projections. It gives exactly \((\Omega/T^Q)^r\).

At the base the last \(r\) coordinates are unchanged by elimination. Choose \(r\) tree primes as before. Their reflections are odd, and their images in the last \(r\) coordinates may be prescribed as a basis using Section 3. This includes \(r=0\) with an empty basis. Again Section 4 gives the entire class groups.

Finally ideal extension after norm is the sum over the vertical subgroup, acting as \(T^{2^m-2^n}\) in characteristic two from layer \(m\) down to \(n\) and back. Norm is surjective, giving the claimed formula for extension. All prime choices can avoid any finite set of rational primes by Chebotarev. Taking the inverse limit proves the theorem.

\section{Dependencies and scope}\label{dependencies-and-scope}

Only classical results are used as inputs: global and local class field theory (including the ray sequence and functoriality of reciprocity), Chebotarev, quadratic Kummer theory, Hilbert 90, the unit theorem, the cyclic Herbrand quotient, Nakayama's lemma and the elementary divisor theorem for a discrete valuation ring. No conjecture or new manuscript is required for the proof. The following are comparisons, not proof inputs.

\begin{itemize}
\tightlist
\item
  Manabu Ozaki, \emph{Construction of \(\mathbf Z_p\)-extensions with prescribed Iwasawa modules}, J. Math. Soc. Japan \textbf{56} (2004), 787--801, \href{https://projecteuclid.org/journals/journal-of-the-mathematical-society-of-japan/volume-56/issue-3/Construction-of-Zp-extensions-with-prescribed-Iwasawa-modules/10.2969/jmsj/1191334086.pdf}{original paper}, Questions A and B, Theorems 1 and 2. The first theorem treats finite modules at all primes. The second constructs free modules over \(\mathbf F_p[[T]]\) at odd primes.
\item
  requirebuzz, \href{https://requirebuzz.github.io/noncyclotomic-iwasawa-module-realization-v1.pdf}{\emph{Realizing Iwasawa modules in noncyclotomic towers: exponent \(p^2\) and extensions}}, first edition, 30 December 2026, Section 7, Theorem 3. Its dyadic family has exactly one finite summand \(\Omega/T\) with arbitrary free rank.
\item
  requirebuzz, \href{https://requirebuzz.github.io/mrn-20270101-19-ozaki-realization-v1.pdf}{\emph{Ozaki's realization problem for Iwasawa modules with \(\lambda=0\)}}, first edition, 1 January 2027, Theorem 1. Its bounded-exponent realization is for odd primes. The use of spare ramified primes to force generation is related to its Section 6.
\end{itemize}

The new claim here concerns \textbf{all modules annihilated by 2}, including any finite list of nontrivial Jordan lengths alongside free rank, or a purely free module. It does not give arbitrary modules killed by 4, general \(\lambda=0\) at 2, or positive \(\lambda\).
\par\medskip
\noindent AI tools used: ChatGPT
\end{document}